\documentclass[11pt,letterpaper]{article}
\usepackage[T1]{fontenc}
\usepackage{lmodern,amsmath,amssymb,amsthm,booktabs,microtype}
\usepackage[margin=1.0in,top=.88in,bottom=.88in]{geometry}
\usepackage{graphicx,xcolor,titlesec,fancyhdr,caption}
\definecolor{ink}{HTML}{192F3A}
\definecolor{pine}{HTML}{205E60}
\definecolor{divider}{HTML}{C4CECE}
\titleformat{\section}{\large\bfseries\sffamily\color{ink}}{\textcolor{pine}{\thesection}}{.7em}{}
\titleformat{\subsection}{\normalsize\bfseries\sffamily\color{ink}}{\textcolor{pine}{\thesubsection}}{.65em}{}
\titlespacing*{\section}{0pt}{2.4ex plus .6ex minus .2ex}{1.15ex plus .2ex}
\titlespacing*{\subsection}{0pt}{1.8ex plus .5ex}{.9ex}
\renewcommand{\headrulewidth}{.3pt}
\renewcommand{\headrule}{\hbox to\headwidth{\color{divider}\leaders\hrule height\headrulewidth\hfill}}
\usepackage[hidelinks]{hyperref}
\pdftrailerid{}
\newcommand{\papertitle}{Quartic electron Hamiltonians with an atomic ground state and odd Green index}
\hypersetup{pdftitle={Quartic electron Hamiltonians with an atomic ground state and odd Green index},pdfauthor={Mark Gladden - Astra models}}
\newtheorem{theorem}{Theorem}
\newtheorem{lemma}[theorem]{Lemma}

\newcommand{\vac}{\mathrm{vac}}
\newcommand{\ket}[1]{\lvert #1\rangle}
\newcommand{\bra}[1]{\langle #1\rvert}
\newcommand{\id}{\mathbf 1}
\newcommand{\Tr}{\mathsf T}
\newcommand{\Gm}{G_{\mathrm m}}
\newcommand{\pin}{\mathrm{pin}}
\newcommand{\bbT}{\mathbb T}
\newcommand{\bZ}{\mathbb Z}
\title{\papertitle}
\author{Mark Gladden - Astra models\\[3pt]{\small EQP.ai research laboratory}}
\date{}
\begin{document}
\thispagestyle{plain}
{\noindent\small\sffamily\bfseries\color{pine}MATHEMATICAL PHYSICS\par}
\vspace{.65em}
{\noindent\fontsize{23}{26}\selectfont\sffamily\bfseries\color{ink}
Quartic electron Hamiltonians with an atomic ground state and odd Green index\par}
\vspace{.85em}
{\noindent\sffamily Mark Gladden - Astra models\quad\textcolor{pine}{\small EQP.ai research laboratory}\par}
\vspace{.65em}
{\color{divider}\hrule height .6pt}\vspace{.3em}
\begin{abstract}
We construct finite-range, number-conserving electron Hamiltonians of degree at most four whose unique ground state on sufficiently large periodic lattices is an exact product of local singlets, with a gap uniform in volume. For any gapped, finite-range four-flavour hopping symbol with zero onsite block on a regular bond graph, sufficiently weak positive coupling realizes its positive spectral bundle, up to constant atomic summands, as that of the full zero-frequency Green matrix in the periodic thermodynamic limit. A resolvent calculation fixes the sign and size of the induced main-orbital hopping. The six charged modes on each undirected bond have a momentum-independent, nonsingular Green block with two positive eigenvalues for its two electrons. Spinful time reversal is preserved for covariant targets. Explicit symbols give an odd two-dimensional index and an odd strong three-dimensional index without a nontrivial many-body ground-state phase.
\end{abstract}

\section{The question and the realization}

An atomic spin singlet can give a vanishing electron Green function at zero frequency: adding an electron and removing one cost the same energy and enter with opposite signs. If the cancellation is lifted by hopping, the sign of that small difference can have a nontrivial dependence on momentum. We ask whether it can carry an odd time-reversal index under three restrictions. The microscopic interactions must have degree at most four in the physical fermions, the ground state must remain exactly a product at nonzero hopping, and the index must be calculated with \emph{all} the electron orbitals. The last restriction matters if extra charged orbitals are used to lower the interaction order.

For an invertible Hermitian matrix $Q(k)$ we write $E_+(Q)$ for the vector bundle of positive eigenspaces over the Brillouin torus. With the Green convention of Section~\ref{sec:green}, $E_+(G(0))$ is the negative spectral bundle of the topological Hamiltonian $-G(0)^{-1}$ \cite{wz}. In class AII it is equipped with the antiunitary map from momentum $k$ to $-k$ whose square is $-1$. Stable equivalence here discards constant atomic bundles of the appropriate symmetry. We discuss the resulting \emph{Green index}, not a topological invariant inferred independently from the many-body state.

Take a finite set $\mathcal D\subset\bZ^d\setminus\{0\}$ with no displacement and its negative both present. For each $\delta\in\mathcal D$, let $t_\delta$ be a nonzero $4\times4$ complex matrix and set
\begin{equation}\label{eq:symbol}
 h(k)=\sum_{\delta\in\mathcal D}
       (t_\delta e^{ik\cdot\delta}+t_\delta^\dagger e^{-ik\cdot\delta}),
 \qquad g=\min_{k\in\bbT^d}\min_{\nu\in\operatorname{spec}h(k)}|\nu|>0 .
\end{equation}
This is the single-vertex-per-cell convention. Blocks with the same displacement are combined first. The undirected graph is simple of degree $z=2|\mathcal D|$. In finite volume use periodic tori large enough that no bonds coincide or form loops.

\newpage\begin{theorem}\label{thm:main}
For every symbol \eqref{eq:symbol} there is a translation-invariant, finite-range, number-conserving family $H(\kappa)$ consisting only of constant, quadratic and quartic terms. The family has four electron modes per lattice vertex and six per undirected bond. For all sufficiently small $\kappa>0$, the following hold.
\begin{enumerate}
\item The unique finite-volume ground state is a product over vertices and bonds, with a positive gap uniform over the periodic volumes. There is a uniformly gapped symmetry-preserving path to decoupled atoms.
\item The periodic thermodynamic limit of the full canonical-electron zero-frequency Green matrix exists and is nonsingular. Its positive bundle is isomorphic to $E_+(h)$ plus a constant complex rank-two summand per bond in a primitive cell. Each summand has the same rank as the electron number of its bond ground state.
\item If $h$ is covariant for physical spinful time reversal in the basis given below, all conclusions hold equivariantly. The Hamiltonian preserves time reversal with square $(-1)^F$ on Fock space.
\end{enumerate}
In particular the two- and three-dimensional examples in Section~\ref{sec:odd} have, respectively, odd AII and odd strong AII Green index.
\end{theorem}

The hopping term will be multiplied by the occupation of an initially empty orbital. It annihilates the ground state. An added or removed main electron changes the Hamiltonians on its incident bonds, allowing that orbital to participate in the charged resolvent. The overlap of two such responses on their one common bond gives a strictly positive coefficient times the target hopping. Proving this coefficient is nonzero is only half of the argument: a single zero eigenvalue in an auxiliary block would invalidate the use of the full topological Hamiltonian.

\paragraph{Related results.}
He, Wu, Meng and Lu found nonzero Green spin Chern numbers in topologically trivial singlet phases of interacting bilayer models \cite[Secs.~II.C--D and III.B]{he}. Their local quartic bilayers give a Green spin Chern number of $+2$ in the trivial singlet regimes, even modulo two. Yang gave an exact one-particle versus many-body Chern discrepancy for a momentum-local interaction \cite{yang}. Pangburn and Gingras explained a failure of single-particle diagnosis using the excitation sectors of coupled interacting chains \cite{pg}. Bollmann et al. distinguished Green-zero topology from quantized transport using a local fractionalized lattice model \cite{boll}. In class A, Gladden's quartet model already gives a quartic realization of a full Green Chern number $-1$ in the product-state phase, with a dressed ground state \cite{quartet}. A separate, earlier EQP AI research note realized the odd AII symbols used below with interactions of degree six. We do not count the symbols or the discrepancy alone as a new result. What those observations do not supply is an odd AII realization at degree four with an exactly undressed product and a nonsingular Green matrix on every extra charged orbital. Thus neither a discrepancy with the ground state nor its explanation in terms of charged sectors is at issue. Likewise, mediators are a standard means of reducing interaction order \cite{cao}. Matching an effective low-energy Hamiltonian alone does not specify the electron-addition and electron-removal amplitudes of the mediators. The conjunction in Theorem~\ref{thm:main} is what the proof addresses.

\section{The Hamiltonian and its gap}

At each vertex $i$ order two spinful orbitals as $1,2,3,4$, by orbital and then by spin. Write $c_i$ for the column of annihilators, $N_i=c_i^\dagger c_i$, and $\ket{ab}=c_{ia}^\dagger c_{ib}^\dagger\ket{\vac}$ for $a<b$. For $J>0$ set
\begin{align}
 H_i&=2J(N_i-2)^2-J(P_i+P_i^\dagger)+J,
 &P_i&=c_{i1}^\dagger c_{i2}^\dagger c_{i4}c_{i3},\notag\\
 \ket{g_i}&=(\ket{12}+\ket{34})/\sqrt 2,
 &H_{\mathrm m}&=\sum_i H_i .\label{eq:maincell}
\end{align}
At charge two the two displayed determinants split into levels $0,2J$ and the remaining four determinants have energy $J$. The sectors of charge one and three both have energy $\Delta=3J$ and those of charge zero and four have energy $9J$. Hence $\ket{g_i}$ is unique at zero energy and its one-particle density matrix is $\id_4/2$.

Put three spinful electron orbitals $a,b,s$ at a common point associated with each undirected edge $e$. Suppress $e$ on local operators. Write $N_a,N_b,N_s$ for their occupations, $N_d=N_a+N_b$, $X=\sum_\sigma(a_\sigma^\dagger b_\sigma+b_\sigma^\dagger a_\sigma)$, and $\mathbf S_o=o^\dagger\boldsymbol\sigma o/2$ for the spin of orbital $o$, with $\mathbf S_d=\mathbf S_a+\mathbf S_b$. For $L>0$, $W>3L/2$, set
\begin{align}
 H_{\pin}&=W[(N_d-1)^2+(N_s-1)^2]-\tfrac32 L(N_s-1)\notag\\[-2pt]
 &\hspace{1cm}+L[\mathbf S_d\cdot\mathbf S_s+\tfrac34N_dN_s].\label{eq:pin}
\end{align}
The bracket is positive semidefinite on the \emph{entire} local Fock space. For $N_s=0,2$ the spectator spin vanishes. For $N_s=1$ use addition of spin $1/2$ to the allowed $d$ spin: for $N_d=0,1,2,3,4$ the minimum of the bracket is respectively $0,0,1/2,3/2,3$. The two-spin singlet and triplet at $(N_d,N_s)=(1,1)$ have bracket $0$ and $1$. The shifted charge penalty is nonnegative and outside $(1,1)$ costs at least $W-3L/2$. Thus adding $M N_b$, $M>0$, leaves the unique zero-energy state
\begin{equation}\label{eq:q}
 \ket{q}=(a_\uparrow^\dagger s_\downarrow^\dagger-a_\downarrow^\dagger s_\uparrow^\dagger)\ket{\vac}/\sqrt2 .
\end{equation}
The shift in \eqref{eq:pin} serves a second purpose: it fixes the sign of the spectator Green block.

For $e=(i,j)$, $j=i+\delta$, let $K_e=c_i^\dagger t_\delta c_j+c_j^\dagger t_\delta^\dagger c_i$ and $D_e=N_i+N_j-4$. With $\lambda>0$, $r=\lambda^2/M$, define
\begin{align}
 H_B&=H_{\mathrm m}+\sum_e\big[H_{\pin,e}+M N_{b,e}
                 +\lambda D_e X_e+4r D_e^2\big],\notag\\
 V&=\sum_e K_e N_{b,e},\qquad H(\kappa)=H_B+\kappa V .\label{eq:ham}
\end{align}
Figure~\ref{fig:bond} shows how the three bond orbitals enter the construction. There are no imposed filling or gauge constraints. Each product of bilinears in \eqref{eq:ham} has at most two creators and two annihilators after normal ordering. Let $\Omega=\bigotimes_i g_i\otimes\bigotimes_e q_e$ in the fermionic tensor product (all factors have even parity). Then $D_e\Omega=N_{b,e}\Omega=0$ and $H(\kappa)\Omega=0$ at every coupling.

\begin{figure}[htbp]
\centering\includegraphics[width=\linewidth]{figures/bond.pdf}
\caption{The six-mode bond atom. A: the line from $i$ to $j$ is hopping conditioned on $N_b$, not hopping through $a$, $b$ or $s$. The box represents one bond atom; the double line denotes the $a,s$ singlet in its ground state. B: each sign refers to both spin modes of a full auxiliary Green block. The shift $-3L(N_s-1)/2$ makes the spectator block negative, leaving two positive modes for two electrons (Section~\ref{sec:aux}).}
\label{fig:bond}
\end{figure}

\begin{lemma}\label{lem:gap}
Put $K_*=\max_e\|K_e\|$, $\beta=2K_*/M$ and $g_0=\min(J,L,W-3L/2,M/2)$. The gap above the simple eigenvalue zero is at least $(1-|\kappa|\beta)g_0$ whenever $|\kappa|\beta<1$.
\end{lemma}
\begin{proof}
For each spin, the square of $\sqrt{M/2}\,b_\sigma+\sqrt{2/M}\,\lambda D_e a_\sigma$ in the form $A^\dagger A$ is nonnegative. Summation gives $\lambda D_eX_e\ge -(M/2)N_{b,e}-2rD_e^2N_{a,e}$. Since $N_{a,e}\le2$, the bond terms other than $H_{\pin,e}$ dominate $(M/2)N_{b,e}$. Hence
\[
 H_B\ge H_{\rm ref}=H_{\mathrm m}+\sum_e[H_{\pin,e}+(M/2)N_{b,e}].
\]
The terms of $H_{\rm ref}$ act on disjoint atoms. On each bond $N_b$ commutes with $H_{\pin}$, so a state outside its joint zero space pays at least $W-3L/2$, $L$ or $M/2$, according to charge, spin or $b$ occupation. The spectral calculation above gives $H_{\rm ref}\ge g_0(1-\ket{\Omega}\bra{\Omega})$. Also $K_e$ commutes with $N_{b,e}$, so in quadratic-form order $-\beta H_B\le V\le\beta H_B$. This gives the stated gap and uniqueness. Scaling $\kappa$ to zero and then $\lambda$ to zero (with $r=\lambda^2/M$) keeps the same ground state and a uniform lower bound. At the endpoint all terms act separately on atoms. Finally, the one-body matrix of $K_e$ has eigenvalues $\pm s_j(t_\delta)$ in singular-value pairs, so on Fock space $\|K_e\|=\sum_j s_j(t_\delta)$.
\end{proof}
\section{Lifting the Green cancellation on the main sites}\label{sec:green}

For canonical modes $d_u$ in a finite torus define the linear maps $C_+\ket u=d_u^\dagger\Omega$ and $C_-\ket u=d_u\Omega$. Let $H_+$ and $H_-$ be the restrictions of $H(\kappa)$ to total charge one above and below that of $\Omega$. With chemical potential zero, the Lehmann expression reads
\begin{equation}\label{eq:leh}
 G(0)=-C_+^\dagger H_+^{-1}C_+
             +(C_-^\dagger H_-^{-1}C_-)^{\Tr}.
\end{equation}
The transpose is in the complete real-space position and flavour basis. It therefore includes momentum reversal when expressed fibrewise. Restricting the sources to main sites gives $C_+=P/\sqrt2$ and $C_-=Q/\sqrt2$ with isometries $P,Q$. Indeed the local one-body density matrix is $\id/2$ and different sites give orthogonal charge defects.

\subsection{An incident-bond matrix element}

At $\kappa=0$ every $N_i$ is conserved. A main addition at site $i$ has $D_e=+1$ on its $z$ incident edges and $0$ elsewhere. The local singlet on such an edge evolves in the two-dimensional space spanned by $\ket0=\ket q$ and the singlet $\ket1$ obtained by replacing $a$ by $b$ in \eqref{eq:q}. There $N_b=\ket1\bra1$, and the edge matrix for addition and its counterpart for removal are
\[
 A=4r\id+\begin{pmatrix}0&\lambda\\\lambda&M\end{pmatrix},\qquad
 A_-=ZAZ,\qquad Z=\operatorname{diag}(1,-1).
\]
The main energy is $\Delta$ for either source. All other edges stay in their vacuum singlets. In particular the two terms in \eqref{eq:leh} cancel exactly on the main space at $\kappa=0$. This cancellation does not discard any main flavour.

For a shared incident edge, define an operator on its two singlet states by taking the vacuum matrix element on the other $z-1$ edge factors:
\begin{align}
 F_z&=(\id\otimes\bra0^{\otimes(z-1)})
  \big(\Delta+\textstyle\sum_{p=1}^z A_p\big)^{-1}
  (\id\otimes\ket0^{\otimes(z-1)}),\notag\\
 f_z&=\bra1F_z\ket0,\qquad \alpha_z=|f_z|^2.\label{eq:f}
\end{align}
For $t>0$ let $p(t)=\bra0 e^{-tA}\ket0$, $q(t)=\bra1 e^{-tA}\ket0$. If $s=\sqrt{M^2+4\lambda^2}$ and $e_\pm=4r+(M\pm s)/2$, then
\[
 q(t)=-\frac{\lambda}{s}(e^{-t e_-}-e^{-t e_+})<0,\qquad p(t)>0.
\]
The Laplace representation in \eqref{eq:f} gives $f_z=\int_0^\infty e^{-\Delta t}q(t)p(t)^{z-1}\,dt<0$. The matrices $A$ are nonnegative by the same completed square as in Lemma~\ref{lem:gap}. Thus $\alpha_z>0$ at every finite $M,\lambda>0$, without taking a large-energy limit.

\begin{lemma}\label{lem:leading}
The exact first derivative on main sources is $\Gm'(0)=(\alpha_z/2)h$ where the argument of the derivative is $\kappa$ and $h$ is the real-space hopping operator.
\end{lemma}
\begin{proof}
Write $R=H_B^{-1}$ on the charge sectors reached by the indicated sources. The derivative of the inverse is $-RVR$. Fix distinct sites $i,j$. A single hopping insertion between an $i$-defect bra and a $j$-defect ket must act on their connecting edge. There is no diagonal contribution since hopping changes the two endpoint occupations. The states obtained by $R$ on the left and right live on the two respective incident stars. The stars share precisely their connecting edge $e$ and no other edge factor, even when the vertices have a common neighbour. The vacuum matrix elements on their unshared edge factors give $F_z$ on both sides and the inserted occupation is $\ket1\bra1$. The auxiliary factor is therefore $\bra0F_z\ket1\bra1F_z\ket0=\alpha_z$. On removal all $A$ are conjugated by $Z$, and conjugation preserves both the edge vacuum projector and $N_b$. Hence the removal factor agrees.

For clarity, the normalized addition matrix element of $K_e$ in row $iu$, column $jv$ is
\[
 2\sum_{m,n}(t_\delta)_{mn}
 \langle c_{iu} c_{im}^\dagger\rangle
 \langle c_{jn}c_{jv}^\dagger\rangle
   =\tfrac12(t_\delta)_{uv}.
\]
Here the expectations are taken in the local main ground states. For a removal source at $j$, the reverse hopping acts. In the product expectation of $c_{iu}^\dagger c_{jn}^\dagger c_{im}c_{jv}$, moving $c_{im}$ past $c_{jn}^\dagger$ contributes one minus sign. The two resulting even local factors have expectations $\delta_{um}/2$ and $\delta_{nv}/2$. The normalized entry is therefore $-(t_\delta^\dagger)_{vu}/2$. Including the other orientation gives $h/2$ and $-h^{\Tr}/2$, respectively. The source norms in \eqref{eq:leh} contribute another $1/2$ to each. Combining the derivative signs and the outer transpose yields $\alpha_z h/4+\alpha_z h/4$, as claimed. Only the vectors adjacent to this one insertion were compressed to incident stars. The one-defect space need not be invariant under $V$.
\end{proof}

\subsection{Uniform error and the infinite lattice}

On the invariant sectors of fixed \emph{total main charge} $2|\Lambda|\pm1$, $H_B\ge H_{\mathrm m}\ge\Delta$: a main configuration there has at least one odd local occupation. The bound applies to all intermediate states in these sectors. On either sector $B=H_B^{-1/2}VH_B^{-1/2}$ has norm at most $\beta$, and
\[
 (H_B+\kappa V)^{-1}=H_B^{-1/2}(1+\kappa B)^{-1}H_B^{-1/2}.
\]
For $|\kappa|\beta<1$ the Neumann series converges in norm. The two main source norms each contribute $1/2$ after compression. The norm of the complete order-$n$ coefficient is at most $\beta^n/\Delta$. Thus, uniformly on torus momenta,
\begin{align}
 \Gm(0,k;\kappa)&=\tfrac12\kappa\alpha_z h(k)+E(\kappa,k),
 &
 \|E(\kappa,k)\|&\le
 \frac{\kappa^2\beta^2}{\Delta(1-|\kappa|\beta)}.\label{eq:rem}
\end{align}
This estimate compares the omitted terms with the signal of order $\kappa$, not just with the excitation gap.

Here the thermodynamic Green function means the limit of these periodic source matrix elements as every side length tends to infinity. To control an inverse, which need not itself be a local operator, root a graph ball $S$ at the source. Allow arbitrary main states on $S$ and arbitrary states on its incident edge set $E(S)$, with the atomic factors fixed elsewhere. Intersect this subspace with the conserved charge sector of the source. It reduces $H_B$: every $N_i$ is conserved; for $e\notin E(S)$ the exterior has $D_e=0$, and for $e\in E(S)$ a fixed exterior endpoint enters only through its scalar $N_i=2$. The exterior main and bond atoms carry zero energy. Thus the restricted positive inverse $R=H_B^{-1}$ is exactly the inverse of the interior matrix with those fixed endpoint charges. This holds for all allowed configurations on $S$, not just one defect.

On that subspace $V$ has insertions only on $E(S)$ because $N_b q=0$ elsewhere. It sends the subspace into the one for $S$ enlarged by one graph step. Starting with the main source at a single vertex, $R(VR)^n$ therefore needs only its radius-$n$ ball and incident edges. For a source on a bond, start with both endpoints; here the charged-sector inverse costs at most $1/g_0$ rather than $1/\Delta$. Once this neighbourhood and its boundary embed without identifications in a torus, the interior matrices are identical to those on every larger such torus. The even exterior factors do not change fermionic signs. This proves exact stabilization at each fixed order, not norm convergence of the uncompressed many-body inverses.

In lattice coordinates the range of an order-$n$ main coefficient is therefore $O(n+1)$, with $O((1+n)^d)$ possible displacements. Each kernel block is bounded by its finite-volume operator norm $\beta^n/\Delta$. Each fixed momentum derivative of the resulting trigonometric polynomial incurs at most another fixed polynomial in $n$. This gives smooth, uniformly convergent Fourier series and all momentum derivatives when $|\kappa|\beta<1$. At arbitrary $k$, approximate by allowed momenta on larger tori, first for finite truncations and then with the uniform norm-tail bound. In particular the sharper estimate \eqref{eq:rem} survives this limit. For
\begin{equation}\label{eq:kappa}
 0<\kappa<\frac{\alpha_z g\Delta}{2\beta^2+\alpha_z g\Delta\beta}
\end{equation}
the right-hand error in \eqref{eq:rem} is strictly less than $\kappa\alpha_z g/2$. The line segment between the leading matrix and the exact main Green matrix avoids zero. Its positive eigenspaces give a bundle isomorphism with $E_+(h)$, equivariant whenever time reversal holds. This argument concerns the Green bundle at fixed positive coupling. The Green matrix itself is singular at the atomic-path endpoint even though the many-body gap does not close.

\section{Signs and filling of every auxiliary block}\label{sec:aux}

The total main charge, each $N_{d,e}$ and each $N_{s,e}$ commute with $H(\kappa)$. Sources with different changes to these conserved numbers are orthogonal under the resolvents. Consequently main--auxiliary, distinct-edge auxiliary, and $d$--$s$ Green elements vanish. In a periodic Bloch basis the auxiliary matrix is a direct sum of momentum-independent edge blocks. Momentum independence alone would not rule out zero eigenvalues.

The four types of $a$ and $s$ source have $b$ empty and all main sites unchanged. The correlated hopping annihilates them and the perturbation $D_eX_e$ vanishes. At the changed orbital, double occupation is spin zero and so is the empty orbital. Applying \eqref{eq:pin} gives the following exact source energies and squared norms, for either spin:
\[
\begin{array}{@{}lccc@{}}\toprule
  &E_{\rm add}&E_{\rm remove}&
       \|d_\sigma^\dagger\Omega\|^2=\|d_\sigma\Omega\|^2\\ \midrule
 a&W+3L/2&W&1/2\\
 s&W&W+3L/2&1/2\\ \bottomrule
\end{array}
\]
For example, adding to $a$ gives $N_d=2,N_s=1$ and spin zero in $a$, hence costs $W+3L/2$. Adding to $s$ gives $N_d=1,N_s=2$, whose positive density cost $3L/2$ cancels the linear shift. The two spin sources in each case have orthogonal images. It follows that
\[
 G_a=\eta\id_2,\qquad G_s=-\eta\id_2,\qquad
 \eta=\tfrac12\left(W^{-1}-(W+3L/2)^{-1}\right)>0 .
\]
The $a$--$b$ elements vanish too: the $a$ addition vectors are eigenvectors orthogonal to the $b$ addition vectors and the $b$ removal vectors vanish.

For $b$ only addition contributes. Write $C_b\ket\sigma=b_\sigma^\dagger\Omega$, an isometry. For any positive invertible $H_+$ and isometry $C_b$,
\[
 C_b^\dagger H_+^{-1}C_b\ \ge\ (C_b^\dagger H_+ C_b)^{-1}.
\]
For instance maximize $2\operatorname{Re}\langle C_b x,y\rangle-\langle y,H_+ y\rangle$ over all $y$ for the left quadratic form, or over $y=C_b w$ for the right one. In the source subspace $N_d=2,N_s=1,N_b=1$. The $a,s$ singlet contributes $-3/4$ to $\mathbf S_d\cdot\mathbf S_s$, and $\mathbf S_b\cdot\mathbf S_s$ compresses to zero because $\mathbf S_s$ has zero expectation in that singlet. The density term contributes $3/2$. Every main hopping has zero expectation in the vertex product. Thus
\begin{equation}\label{eq:b}
  -G_b=C_b^\dagger H_+^{-1}C_b\ge
                 (W+M+3L/4)^{-1}\id_2 .
\end{equation}
This lower bound and the many-body gap control the block uniformly. There is a positive subspace only on $a$ and it has dimension two, precisely the auxiliary electron count. The result holds for the whole gapped interval of Lemma~\ref{lem:gap}. Together with \eqref{eq:kappa} this proves the first two assertions of Theorem~\ref{thm:main}.

\section{Odd two- and three-dimensional Green indices}\label{sec:odd}

Let $\tau_j$ and $\sigma_j$ denote Pauli matrices on the two main orbitals and on spin. The physical antiunitary is $\Theta=(\id\otimes i\sigma_y)\mathcal K$ on the one-electron space, where $\mathcal K$ is complex conjugation in the chosen basis. It acts in the same spin convention on every auxiliary orbital. The main pair determinants and the auxiliary singlet are invariant. The terms $X_e,D_e,N_{b,e}$ are even, and the spin scalar in \eqref{eq:pin} is invariant. If $\Theta h(k)\Theta^{-1}=h(-k)$, uniqueness of the Fourier coefficients gives $\Theta$ covariance on each hopping term. Second quantization then gives $\Theta^2=(-1)^F$ and all resolvent and bundle homotopies used above respect this symmetry. The positive auxiliary pair has a constant time-reversed basis. This verifies the symmetry assertion.

To exhibit the indices, let $\Gamma_j=\tau_x\otimes\sigma_j$ ($j=1,2,3$), $\Gamma_4=\tau_z\otimes\id$. The first three change sign under $\Theta$ and inversion $I=\Gamma_4$, whereas $\Gamma_4$ is even. Consider
\begin{align}
 h_d(k)&=\sum_{j=1}^d\sin k_j\,\Gamma_j + m_d(k)\Gamma_4,\notag\\
 m_2(k)&=\cos k_1+\cos k_2+\cos(2k_1),\notag\\
 m_3(k)&=\cos k_1+\cos k_2+\cos k_3+2\cos(2k_1).\label{eq:dirac}
\end{align}
Both are range two with zero onsite block. The Clifford relations give eigenvalues $\pm(\sum_j\sin^2k_j+m_d(k)^2)^{1/2}$ with multiplicity two. At inversion-fixed momenta all sines vanish. If $n$ is the number of $\pi$ coordinates, the mass equals $3-2n$ in two dimensions, $5-2n$ in three. None is zero and in either case precisely the all-$\pi$ mass is negative. The one positive Kramers pair at such a momentum has inversion parity $\operatorname{sgn}(m_d)$. The Fu--Kane product \cite{fk}, taken for $E_+(h_d)$, is therefore $-1$ in both dimensions. In three dimensions this is the \emph{strong} product over all eight momenta. Inversion was only used to compute the index of the target. The homotopy of the full Green problem needs only time reversal.

Here the vertex degree is six in two dimensions and eight in three. There are $4+6z/2=22$ and $28$ physical modes per primitive cell, respectively. The actual fillings are $2+2z/2=8$ and $10$, exactly the full positive-Green ranks. To see that the allowed couplings are nonempty quantitatively, put $S=\sum_j\sin^2 k_j$. If $S\ge1/9$, the spectral gap about zero is at least $1/3$ at that momentum. Otherwise replace each cosine by its nearest sign. Each replacement costs at most $\sin^2 k_j$, and changing $\cos(2k_1)$ to $1$ costs $2\sin^2 k_1$. Hence the mass differs from a fixed-point mass by at most $3S$ or $5S$, respectively, giving $g\ge1/3$. The nearest-neighbour Fourier blocks $(\Gamma_4-i\Gamma_j)/2$ have two unit singular values and two zero ones (square the modulus using anticommutation). The second-neighbour blocks are $\Gamma_4/2$ and $\Gamma_4$, so $\beta=4/M$ and $8/M$. For example take $J=\lambda=1$, $L=2$ and $W=M=10$. In \eqref{eq:f}, use
\[
 p(t)=\tfrac12(1+M/s)e^{-t e_-}+\tfrac12(1-M/s)e^{-t e_+}.
\]
Expanding $p(t)^{z-1}$ and integrating exponentials gives $\alpha_6\simeq1.77754\times10^{-4}$ and $\alpha_8\simeq1.26071\times10^{-4}$. With the conservative $g=1/3$ in \eqref{eq:kappa}, the sufficient upper endpoints are approximately $5.55\times10^{-4}$ and $9.85\times10^{-5}$. These are not phase boundaries. Figure~\ref{fig:controls} shows the finite-star controls and the fixed-point masses; neither bulk index is assigned from a finite lattice.

\begin{figure}[htbp]
\centering\includegraphics[width=\linewidth]{figures/controls.pdf}
\caption{Star controls and signed Dirac masses. A: each dot is a separate inversion of the finite star in \eqref{eq:f} at the parameters above. The larger dots are the degrees used by the two AII examples. B: masses from \eqref{eq:dirac} at inversion-fixed momenta, grouped by the number $n$ of $\pi$ coordinates. Each cell represents $\binom{d}{n}$ momenta. Only the all-$\pi$ point has negative parity in either dimension. Neither panel is a finite-lattice computation of the bulk index.}
\label{fig:controls}
\end{figure}

\paragraph{Limits of the construction.}
The state stays atomic because a hopping event requires occupancy of $b$. If the three orbitals of a bond are colocated and link phases are attached only to $K_e$, every link-current derivative of the microscopic Hamiltonian annihilates $\Omega$. Arbitrary choices of these phases leave the norm estimate in Lemma~\ref{lem:gap} unchanged. A scalar potential coupled to the charge of each vertex or each complete bond acts on $\Omega$ by a scalar. These statements concern only this coupling, not a general electromagnetic or Hall-response formula. Zero-field rank agreement is not a magnetic-field filling identity. The construction does not supply an ordinary hopping plus onsite Hubbard model, a minimal-orbital implementation, or stability of this exact state and charge selection under generic perturbations.

\paragraph{Comparison with earlier constructions.}
In the exchange bilayer of He et al.\ \cite[Eq.~(3), Figs.~8--9]{he}, charge is conserved in each layer and the layers are equivalent. Their numerical spin-up Chern number $+2$ therefore gives $+1$ in each layer block: one layer has odd Green parity, but the full pair is even. Their pair-hopping model also contains the local superposition of doubly occupied orbitals used here, up to a relative phase \cite[Eq.~(7)]{he}. In Yang's model \cite[Eqs.~(9)--(10)]{yang}, the positive Green eigenspace in each orbital block follows the bare two-band symbol on gapped slices. The product is over momenta, not over spatial atoms, and the interaction is not finite range in position.

A separate local construction \cite{finite} realizes prescribed full Green sign bundles over a common product ground state while matching finite Green data and the joint energy and charge spectrum. It permits higher-order interactions. Theorem~\ref{thm:main} imposes the quartic bound and preserves spinful time reversal for covariant targets; it does not establish those data-matching conclusions at degree four. Strong-coupling calculations for interacting superconductors \cite{you} connect a hopping-dependent Green function to an atomic limit, but ordinary hopping dresses that product. In Mott insulators the dispersion of Green zeros can reflect the underlying bands \cite{wagner}, with spin correlations renormalizing the hopping \cite{lehmann}; this does not prescribe the full sign bundle on an unchanged product. The spin gadget in \cite[Sec.~IV, Eq.~(28)]{cao} already combines an operator-controlled ancilla flip with an interaction conditional on ancilla excitation. Its spectral approximation does not determine the charged mediators' electron Green matrix.

\section*{AI disclosure}
Mark Gladden directed the research at EQP AI, selected the problems, substantially developed performant research and validation methods, and oversaw the work. Astra models and generative AI assisted with mathematical derivations, literature analysis, critique, figures, and manuscript preparation. The results are presented with written proofs. No human proof verification or formalization is claimed.

\end{document}